\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=.98in,right=.98in,top=.83in,bottom=.76in,headheight=14pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{graphicx,xcolor,caption,fancyhdr,titlesec}
\definecolor{Ink}{HTML}{203C46}
\definecolor{Accent}{HTML}{28625F}
\definecolor{Quiet}{HTML}{526165}
\usepackage[hidelinks]{hyperref}
\titleformat{\section}{\large\bfseries\color{Ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .5ex minus .4ex}{1.1ex}
\titleformat{\subsection}{\normalsize\bfseries\color{Ink}}{\thesubsection}{.65em}{}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={What magnetic tidal multipoles determine about a spherical star},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\D}{\mathcal D}
\newcommand{\Id}{\mathrm I}
\allowdisplaybreaks[2]
\title{What magnetic tidal multipoles determine about a spherical star}
\author{Mark Gladden - Astra models\\[-1pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{Ink}What magnetic tidal multipoles determine\\[2pt] about a spherical star\par}
\vspace{.7em}
{\large Mark Gladden - Astra models\par}
{\small EQP.ai research laboratory\par}
\end{center}
\begin{abstract}
A globally neutral star can carry internal charge and can acquire an exterior electromagnetic field under a magnetic-type gravitational tide. For regular spherical Einstein--Maxwell equilibria of comoving, minimally coupled variational fluids with an invertible current-to-momentum matrix on the active species, we show that the retarded irrotational magnetic response differs from the Schwarzschild response at some degree in every multipole set whose reciprocal sum diverges. Zero applied electromagnetic tide selects a decaying exterior solution, not a zero surface field. After angular continuation, the leading boundary response in the physical metric component survives this exterior matching even though the stationary action is indefinite. Separately, for a neutral isotropic perfect fluid with known mass, fixed exterior normalization and specified static or irrotational branch, the same sampling condition determines the radial metric, pressure and energy density of one equilibrium. A two-variable first-order system recovers these profiles from the scalar angular potential. The conclusions concern exact data, not an equation of state outside the sampled equilibrium or a finite-precision test for a horizon.
\end{abstract}

\section{The two inverse questions}
Suppose a body has a Schwarzschild exterior and its magnetic-type tidal response vanishes at every even multipole. Testing the quadrupole alone leaves open the possibility of an accidental cancellation. Testing all even multipoles is different: their reciprocal sum diverges. We show that this exact data set rules out a specified class of regular fluid interiors, even when internal electric charge can induce an electromagnetic response. Here magnetic-type refers to odd parity of the \emph{gravitational} perturbation. Setting the applied electromagnetic tide to zero does not turn off the electromagnetic field it induces.

For a second question, remove the charges and keep the fluid isotropic. Instead of asking only whether a response vanishes, retain its amplitude relative to the applied tide. Can two stars have the same magnetic sequence despite having different pressure or density profiles? We show uniqueness when their exterior mass and response conventions agree, and the same physical branch is used. The first question involves two coupled channels and an exterior matching condition. The second involves a scalar inverse problem and the isotropic equilibrium equations. We do not reconstruct a charged multifluid interior from its metric response.

Write $z_\ell=\ell(\ell+1)$, $\ell\ge2$. At a fixed exterior sphere the two independent Schwarzschild axial metric solutions can be taken to be the horizon-regular applied solution and the solution decreasing as $r^{-\ell}$ at infinity. These are the usual applied and response solutions in a fixed normalization \cite{bp}. By the response we mean the coefficient of the second relative to the first. Thus its vanishing means equality of the exterior metric boundary line with that of Schwarzschild. Throughout, comparisons are made at common mass $M>0$. We use $G=c=1$ and Gaussian electromagnetic units.

\begin{theorem}[Charged fluids]\label{th:charged}
Assume the regularity, constitutive, matching and preparation conditions of Section~\ref{sec:model}. For a magnetic-type gravitational tide and no applied electromagnetic tide, let $Z$ consist of those $\ell\ge2$ for which the retarded irrotational gravitational response is zero. Then
\[
                 \sum_{\ell\in Z}\frac{1}{\ell}<\infty .
\]
Consequently, simultaneous zeros of the magnetic and electric \emph{gravitational} responses satisfy the same bound whenever both are defined.
\end{theorem}

\begin{theorem}[One equilibrium from its magnetic data]\label{th:inverse}
Consider two uncharged, isotropic perfect-fluid equilibria with regular centers, compact material support, positive lapse and radial factor, the regularity stated in Section~\ref{sec:inverse}, and the same Schwarzschild mass and normalization at infinity. Use one specified common branch, strictly static or retarded irrotational. If their magnetic amplitude ratios in a common exterior basis agree on a set $\Lambda$ with $\sum_{\ell\in\Lambda}1/\ell=\infty$, their areal-radius metric profiles, equilibrium pressure and energy density coincide (almost everywhere for piecewise defined matter, and pointwise at their continuity points).
\end{theorem}

\paragraph{Relation to earlier work.}
Binnington and Poisson established the vanishing black-hole Love numbers \cite{bp}. Landry and Poisson derived the branch-dependent axial fluid equations \cite{lp}, and Pani et al.\ clarified the irrotational zero-frequency limit \cite{pani}. The neutral multifluid calculation of Carlier and Chamel \cite{cc} is distinct from the present system with a responding Maxwell channel. The minimal charged momentum used below is standard in the variational theory of currents \cite{andersson}. Mixed electromagnetic and gravitational responses are themselves familiar in charged black-hole exteriors \cite{rai}; Chakraborty et al.\ find a vanishing conservative response matrix for Kerr--Newman black holes \cite{ckps}. These are forward results for horizons; our comparison has a regular matter center and no exterior background charge.

Gerlach and Sengupta derived the coupled odd-parity Einstein--Maxwell equations on spherical material backgrounds, with the matter momentum and current as sources \cite[Secs.~V--VI]{gs}. The canonical momentum shift for charged currents is explicit in Carter and Langlois \cite[Eq.~(14)]{cl}. Cardoso et al.\ retained an induced Maxwell perturbation with no applied electromagnetic tide for a charged horizon \cite[Eqs.~(39)--(42)]{cardoso}; Leaker, Pitre and Poisson computed mass multipoles of a net-charged fluid forced by a charged companion \cite{leaker}. Here the retarded fluid equations fix the sources, and the induced field must be matched through a globally neutral star. Once that matching condition is imposed, the high-energy estimate for the metric component follows from the matrix Jost asymptotics of Bondarenko \cite[Sec.~2]{bond}.

Daud\'e and Nicoleau recover parameters of a black-hole family from fixed-energy Dirac scattering on such angular sets \cite{dn}. Daud\'e, Kamran and Nicoleau recover a warping function from scalar Steklov data \cite{dkn}. Neither comparison fixes one physical port of a coupled matter system. The additional issue for Theorem~\ref{th:charged} is whether the continued matrix problem retains a detectable discontinuity in a \emph{particular} coordinate after eliminating the other one. We derive that coordinate and its physical termination before applying half-line estimates. For Theorem~\ref{th:inverse} the comparison is with Suvorov's stellar reconstruction from temporal axial potentials using the equilibrium equations \cite[Sec.~3.1, Eqs.~(18)--(21)]{suvorov}. Here the input is one static sequence indexed by angular degree. One resulting scalar potential, rather than a family of temporal potentials, supplies a closed two-variable inversion.

For the neutral problem, Landry and Poisson's leading post-Newtonian expression \cite[Eqs.~(6.19)--(6.20)]{lp} already gives density moments on either branch. With the mass normalization fixed, density identification at that order follows by M\"untz density; this is an implication of their formula, not an exact relativistic inversion. The neutral forward operators also have counterparts in the stationary twist equation for flow aligned with the Killing field \cite[Eq.~(4)]{rz} and the five-dimensional form of the dragging equation \cite[Eqs.~(24), (34)--(43)]{pareja}. Pressure isotropy as a relation between two metric functions is explicit in Rahman and Visser \cite[Eq.~(2.9)]{rv}.

The neutral samples-to-potential step is an instance of scalar radial inverse theory. In the auxiliary radius $e^x$, the endpoint data give a radial Schr\"odinger boundary line. Matching this line to free waves at fixed positive energy puts it under Ramm's partial-phase-shift theorem \cite{ramm}, with the same reciprocal-sum condition. Daud\'e et al.\ give the corresponding radial Dirichlet-to-Neumann and Weyl-function relation and moment representation \cite[Secs.~2.3, 3.1--3.2]{dmmn}. These results recover an effective potential, not the physical profiles; Theorem~\ref{th:inverse} uses isotropy and exterior data for the latter step. In parallel preprints, Nakanogoya and Hirata \cite{nh,nh2} compare black-hole exteriors using static \emph{test-scalar} Love numbers at all sufficiently large degrees. Their tail conditions concern recovery of one exterior metric combination, rather than a fluid interior from gravitational tides.

\section{The retarded branch and its radial equations}\label{sec:model}
The background metric and electric potential are
\[
 ds^2=-N^2dt^2+b^{-2}dr^2+r^2d\Omega^2,\quad
 b^2=1-\frac{2m(r)}r,\qquad A=\Phi(r)\,dt .
\]
We require $b,N>0$, one smooth center, $N=N_c+O(r^2)$ with $N_c>0$, and $b=1+O(r^2)$. The regular expansions may be differentiated to the orders used below. With $F=dA$ and $\nabla_\nu F^{\mu\nu}=4\pi j^\mu$, put
\begin{equation}
 Q=\frac{r^2b\Phi'}N,\qquad Q'=\frac{4\pi r^2\rho_c}{b},
 \qquad Q(r)=O(r^3)\quad(r\to0).
 \label{gauss}
\end{equation}
A prime denotes an areal-radius derivative. Fix $R_0>2M$ strictly outside all material and background charge. The total charge is zero, so $Q=0$ and $N=b=\sqrt{1-2M/r}$ in an exterior collar and beyond.

There are finitely many separately conserved, nondissipative isentropic Carter currents, comoving in the static background. Their master function is algebraic in their scalar products and the Maxwell coupling is minimal. There are no additional gauge fields, background relative flows, elastic variables, reactions, derivative polarization, or independent circulation perturbations. We assume the indicated retarded irrotational limit is well defined with no freely excited homogeneous material mode. The mechanical current-to-momentum matrix is nonsingular on the active species, with finite piecewise-smooth coefficients and susceptibility. Coefficients are piecewise sufficiently differentiable, with finite interfaces and ordinary value/flux matching such that the transformed system below has bounded coefficient functions and continuous values and first derivatives after the first-derivative removal. In particular no derivatives of interface jumps are treated as ordinary potentials. No thin shell, sheet charge or surface action prescribing a separate boundary law is admitted.

In taking the retarded limit we require regular limiting fields: time derivatives of the metric and Maxwell perturbations do not leave extra stationary sources. This assumption does not follow from the stationary constraint.

Let $S_A$ be a divergence-free axial vector harmonic on the unit sphere, and set $\delta g_{tA}=hS_A$, $\delta A_A=aS_A$. Denote the species rest densities and charges by $n_s,q_s$, and let $\rho_c=\sum_s n_s q_s$. The canonical fluid momentum is $\pi^s_\mu=\mu^s_\mu+q_s A_\mu$. In the axial sector there is no independent thermodynamic scalar perturbation. The angular Euler equation $n_s^\nu(d\pi^s)_{\nu A}=0$ linearized on this comoving electric background gives $\partial_t\delta\pi^s_A=0$ in the axial projection: gradients of scalar perturbations have no axial projection and the unperturbed angular canonical vorticity vanishes. At nonzero frequency this fixes the canonical perturbation to zero. Taking the retarded limit afterwards yields
\begin{equation}
 \delta\mu^s_A=-q_s aS_A,\qquad
 \delta n_A^t=-(\mathcal K^{-1}q)^t aS_A,\qquad
 \sigma=q^T\mathcal K^{-1}q ,
 \label{eliminate}
\end{equation}
where the superscript $t$ in $\delta n_A^t$ indexes species, not time and $\delta\mu_A^s=\sum_t\mathcal K_{st}\delta n^t_A$. This fixes covariant momenta, not coordinate velocities. For independent species $\sigma=\sum_s n_s q_s^2/\mu_s$, with $\mu_s$ the chemical potential. No positivity inequality for the Love number or for the full stationary action is assumed.

For the variational stress $T^\mu{}_\nu=\Psi\delta^\mu{}_\nu+\sum_s n_s^\mu\mu^s_\nu$, the spatial momentum projection is $S_A^{\rm fl}=\sum_s n_s\delta\mu^s_A=-\rho_c a S_A$; the pressure term has zero normal-tangential projection. Also $j_A=-\sigma aS_A$. The Maxwell momentum projected along the same harmonic is $-bQa'/(4\pi r^2)$. Hence Gauss' law combines the two sources into
\begin{equation}
 S_A^{\rm tot}=-\frac b{4\pi r^2}(Qa)'S_A.
 \label{mom}
\end{equation}
To exhibit the radial constraint take an axisymmetric representative $S_\phi=S(\theta)$, $\partial_\theta^2 S-\cot\theta\,\partial_\theta S=-z_\ell S$. The nonzero components of the linearized extrinsic curvature are $K_{r\phi}=(h'-2h/r)S/(2N)$ and $K_{\theta\phi}=h(\partial_\theta S-2\cot\theta S)/(2N)$. Their trace vanishes. Axisymmetry removes the $-K^{jk}\partial_\phi\gamma_{jk}/2$ term in the divergence. With $\sqrt\gamma=r^2\sin\theta/b$, the constraint $D_jK^j{}_\phi=8\pi S_\phi^{\rm tot}$, divided by $S$ and multiplied by $2N/b^2$, has radial part
\[
 \frac{N}{br^2}\frac{d}{dr}\!\left[\frac{br^2}{N}\left(h'-\frac{2h}{r}\right)\right]
       +\frac{2-z}{b^2r^2}h .
\]
The $2-z$ follows by differentiating $\sin\theta(\partial_\theta S-2\cot\theta S)$. Equating this expression to $16\pi N S_\phi^{\rm tot}/(b^2S)$ and inserting \eqref{mom} gives
\begin{align}
 h''+\left(\frac{b'}b-\frac{N'}N\right)h'
 +\left(C_0-\frac z{b^2r^2}\right)h
 +\frac{4N}{br^2}(Qa)'&=0, \label{geq}\\
 C_0=-\frac2{r^2}-\frac{2b'}{br}+\frac{2N'}{Nr}+\frac2{b^2r^2}. &\notag
\end{align}
Here and below $z=z_\ell$ on physical modes. For Maxwell's equation the radial flux is $Nb a'+Qh/r^2$. Raising the index in $j_A$ gives $j^A=-(\sigma a+\rho_c h/N)S^A/r^2$. The $Q'h/r^2$ in the flux derivative cancels the term $4\pi\rho_c h/b$ by \eqref{gauss}. The remaining equation reads
\begin{equation}
 (Nb a')'-\left(\frac{zN}{br^2}+\frac{4\pi N\sigma}{b}\right)a
       +Q(h/r^2)'=0. \label{eeq}
\end{equation}
In particular entrainment can affect $\sigma$ without adding a free displacement amplitude in this branch. The two couplings in \eqref{geq}--\eqref{eeq} do not disappear simply because $Q(R_0)=0$.

\section{The two channels on a common angular coordinate}
The stationary gravitational shift has a positive spatial derivative term in the ADM action, while the spatial Maxwell magnetic derivative term has the opposite sign. One must not infer a positive angular quadratic form from ordinary positive time-dependent kinetic energy. The useful structure here is instead the equality of the two \emph{principal differential operators} after putting each equation in its own normal form.

Set $h=2H$. The diagonal Sturm--Liouville factors in \eqref{geq} and \eqref{eeq} are
\[
 (p_g,w_g)=\left(\frac bN,\frac1{Nbr^2}\right),\qquad
 (p_e,w_e)=\left(Nb,\frac N{br^2}\right).
\]
In both cases $\sqrt{w_i/p_i}=1/(rb)$. Define $x$ by $dx/dr=1/(rb)$, $x(R_0)=0$. The center lies at $x=-\infty$, with $r$ asymptotic to a positive constant times $e^x$. Write
\[
 \rho_g=(Nr)^{-1/2},\quad \rho_e=(N/r)^{1/2},\quad
 v=(\rho_g H,\rho_e a)^T,\quad s_i=(\log\rho_i)_x .
\]
For a scalar component the diagonal potential acquires $\rho_{i,xx}/\rho_i$. Substituting also in the mixing terms gives
\begin{align}
 -v_{xx}+A v_x+Bv&=-zv,\quad
 A=\begin{pmatrix}0&-2Q/r\\-2Q/r&0\end{pmatrix},\label{normal1}\\
 B_{gg}&=\rho_{g,xx}/\rho_g-r^2b^2 C_0,\qquad
 B_{ee}=\rho_{e,xx}/\rho_e+4\pi r^2\sigma,\notag\\
 B_{ge}&=-2bQ'+(2Q/r)s_e,\qquad
 B_{eg}=(2Q/r)s_g+4Qb/r .\notag
\end{align}
For instance, the derivative on $Qa$ produces both the $Q'$ and the $s_e$ term. The derivative on $h/r^2$ produces the $4Qb/r$ term. With $J=\diag(1,-1)$ one has $A^TJ+JA=0$, and $s_g+s_e=-b$ gives $B_{ge}+B_{eg}=(A_{ge})_x$. These identities record the original signed formal symmetry, not a Euclidean self-adjointness assumption.

We have $A=O(e^{2x})$, $A_x=O(e^{2x})$, and $B=\tfrac14\Id+O(e^{2x})$ at the center. Indeed $Q/r=O(r^2)$, $r^2C_0=O(r^2)$ and both $\rho_i$ are proportional to $e^{-x/2}(1+O(e^{2x}))$ to the required derivative orders. Solve $T_x=AT/2$, $T(0)=\Id$. Integrability of $A$ bounds $T,T^{-1}$ and gives finite invertible limiting matrices at the center. Differentiating $T^TJT$ shows it remains $J$. With $v=Tu$ the equation becomes
\begin{equation}
 -u_{xx}+Vu=\lambda u,\qquad
 \lambda=-z,\qquad V=T^{-1}(-T_{xx}+AT_x+BT).
 \label{normal}
\end{equation}
Thus $V$ is real and bounded, generally not Hermitian, and $V-\tfrac14\Id$ is integrable on $(-\infty,0]$. The scalar limiting multiple of the identity is unchanged by the limiting similarity. Crucially, $T=\Id$ on the vacuum collar because $Q=0$ there. Neither the value nor the derivative of the physical metric component at the observation point has been mixed into the electromagnetic component.

At the center the regular integer mode selects the decaying solution space of \eqref{normal}: its Liouville amplitudes have the $e^{(\ell+1/2)x}$ rather than the $e^{-(\ell+1/2)x}$ behavior. In the exterior the condition of zero applied electromagnetic tide selects $a\sim r^{-\ell}$, or $v_e\sim\mathrm{const}\,e^{-(\ell+1/2)x}$ at infinity. On $[0,\infty)$ its potential is $\rho_{e,xx}/\rho_e=\tfrac14+O(e^{-x})$, since $b=N=1+O(1/r)$ there at large $r$. The physical continuation problem therefore consists of the two-component left half-line and the scalar electromagnetic right half-line. Their electromagnetic values and increasing-$x$ derivatives agree at $0$. Only the gravitational value at $0$ is prescribed; one must solve for the electromagnetic value. We write $\D=u_{g,x}(0)$ for the solution normalized to $u_g(0)=1$.

Figure~\ref{fig:junction} distinguishes the metric port, where a value is fixed, from the electromagnetic port, where the exterior imposes a derivative relation.
\begin{figure}[htbp]
\centering\includegraphics[width=.96\linewidth]{figures/junction.pdf}
\caption{Boundary conditions for the continued two-channel problem (schematic). The two left channels can couple inside the star. At $x=0$ the exterior gravitational basis is already known, so only its boundary line is needed. For the electromagnetic field, exterior decay relates the derivative to its unknown boundary value; it does not impose $a(0)=0$. Arrows indicate the infinite ends of the auxiliary intervals, not propagation in time.}
\label{fig:junction}
\end{figure}

\section{From discrete multipoles to the boundary response}
We give the interpolation and the large-energy calculation separately. The former uses a shift into a coercive region. The latter uses oscillatory boundary values on the same sheet.

\begin{lemma}[Interpolation]\label{lem:interp}
Let $z=k^2+c$, where the real number $c$ is chosen so that the Schwarzschild axial potential plus $c$ is nonnegative. In some half-plane $\Ree k>a_0$, the normalized stellar response $\D/k$ is analytic and has positive real part. The same holds for Schwarzschild. Matching magnetic responses on a multipole set with divergent reciprocal sum forces equality of their analytic response germs.
\end{lemma}
\begin{proof}
On the two intervals integrate \eqref{normal} against the conjugate solution in the ordinary Euclidean norm, not the signed form. The hidden endpoint terms cancel by derivative and value matching. The only remaining endpoint term is $\D$ since $u_g(0)=1$. Thus
\[
 \D=E_1+k^2 E_0+W,\qquad E_1=\int |u_x|^2,\quad E_0=\int |u|^2,\quad |W|\le C E_0 .
\]
All integrals sum the channels that are present on each interval, and $C$ bounds the operator norm of $V+c\Id$ on both. Writing $\alpha=\Ree k$ gives
\begin{equation}
 \Ree(\D/k)\ \ge\ \frac{\alpha}{|k|^2}E_1+
                   \left(\alpha-\frac C{|k|}\right)E_0 .
 \label{coer}
\end{equation}
For $\alpha>a_0>\sqrt C$ the bound is strictly positive on any nonzero solution. Existence as well as uniqueness follows from the same inequality. Take the $H^1$ space on the network with common hidden trace and zero metric trace at the junction. The sesquilinear weak form of the differential operator plus $k^2+c$, divided by $k$, is bounded and coercive there for fixed such $k$. Lift the prescribed metric trace by a compactly supported $H^1$ function and solve for the remainder by complex Lax--Milgram. The weak solution gives the derivative matching and is square integrable at the infinite ends. Local analytic inversion of this invertible form, followed by the boundary pairing with a fixed unit-trace lift, gives analytic dependence of the derivative on $k$. For Schwarzschild integrate its scalar equation with the regular inner boundary condition of Section~\ref{sec:jump}. Its potential plus $c$ is nonnegative, so the corresponding estimate on its form domain is positive without the bounded-perturbation error; the form norm there includes this potential term. In particular neither boundary response has high-degree Dirichlet poles in this half-plane.

At $R_0$ the physical derivative $h'/h$ and the canonical one satisfy the same affine relation for the star and Schwarzschild:
\begin{equation}
 \D=-S_0+R_0 b_0\,h'(R_0)/h(R_0),\qquad
 S_0=\tfrac12(\log Nr)_x(0),\quad b_0=b(R_0).
 \label{affine}
\end{equation}
These boundary ratios require two distinct nonvanishing conditions. Coercivity excludes zero metric trace for a nontrivial regular solution. To exclude a pole of the physical amplitude ratio, suppose instead that the applied metric coefficient vanishes: the exterior metric field must then decay. For large real $k$, the normalized interior derivative is positive by \eqref{coer} (the solution is real). But the decaying exterior \emph{metric} solution $w$, in the same Liouville normalization $w(0)=1$, has
\[
 -w_x(0)=\int_0^\infty\bigl(|w_x|^2+(V_g^{\rm ext}+c+k^2)|w|^2\bigr)\,dx>0 .
\]
Here the Schwarzschild exterior potential is real and bounded on $r\ge R_0$; the minus sign is the right interval's endpoint sign. Its derivative cannot match the interior one. Thus the applied coefficient is nonzero at sufficiently large sampled degrees as well.

At a zero response the common exterior line therefore gives the same $\D$ at $k_\ell=\sqrt{z_\ell-c}$ for all sufficiently large such $\ell$. The Cayley transform $(w-1)/(w+1)$ of $w=\D/k$ is bounded analytic. If the difference of the two transformed responses were not identically zero, its zeros in $\Ree k>a_0$ would obey the half-plane Blaschke condition
\[
 \sum_\ell \frac{\Ree(k_\ell-a_0)}{1+|k_\ell-a_0|^2}<\infty .
\]
Since $k_\ell=\ell+O(1)$, this contradicts the hypothesis. Invert the Cayley transform to obtain the asserted equality. The same reasoning compares two regular stars, not only a regular star and Schwarzschild.
\end{proof}

\section{Why the metric coordinate cannot lose the discontinuity}\label{sec:jump}
Take $\lambda=\tfrac14+\tau^2$ as the limit from the upper energy half-plane, $\tau>0$. Use the branch $\Imm\tau>0$ in the upper $\lambda$ half-plane. In the gravitational and electromagnetic channels at the left end, the outgoing boundary limit comes from $e^{-i\tau x}$, which decays as $x\to-\infty$ on this sheet. At the right end it comes from $e^{i\tau x}$. These are continuations of the decaying branches at the negative energies where the physical $k_\ell$ lie.

For clarity, on a half-line with coordinate $t\ge0$ directed \emph{toward} its infinite end, let $U$ denote the integrable matrix or scalar potential after subtracting the threshold $1/4$. The Jost matrix $F(t,\tau)$ satisfies
\[
 F(t,\tau)=e^{i\tau t}\Id+
   \int_t^\infty \frac{\sin(\tau(s-t))}{\tau}\,U(s)F(s,\tau)\,ds .
\]
After removing $e^{i\tau t}$, the weighted kernel is bounded by $1/|\tau|$ for $\Imm\tau\ge0$. Volterra iteration then gives $F(0,\tau)=\Id+O(1/|\tau|)$. Differentiation of the integral, whose weighted cosine kernel is bounded by one, gives $F_t(0,\tau)=i\tau\Id+O(1)$. These estimates include large real $\tau$ and use no Hermitian assumption; see \cite[Sec.~2, Eqs.~(3)--(5)]{bond} for this construction. Restoring the increasing-$x$ derivative at the junction, the Dirichlet-to-Neumann matrices (that is, $F_xF^{-1}$) are
\[
 L_-=-i\tau\Id+O(1),\qquad L_+=i\tau+O(1)
\]
on the left and right, respectively. In particular the off-diagonal entries of $L_-$ are $O(1)$, not of order $\tau$.

The junction conditions give a scalar elimination, not a choice of an arbitrary surface impedance. If $a_0^*$ denotes the common \emph{transformed} electromagnetic value, then
\[
 (L_-)_{eg}+(L_-)_{ee}a_0^*=L_+a_0^* .
\]
Consequently
\begin{equation}
 \D=(L_-)_{gg}-(L_-)_{ge}
       [(L_-)_{ee}-L_+]^{-1}(L_-)_{eg}
     =-i\tau+O(1).
 \label{jump}
\end{equation}
The denominator is $-2i\tau+O(1)$ and the correction to the first block is $O(1/\tau)$. Thus the complex boundary value in the physical metric coordinate has an imaginary part of order $-\tau$. An arbitrary rotation of a signed source would not justify this conclusion.

For comparison the Schwarzschild radial coordinate $y=\operatorname{arcosh}(r/M-1)$ increases from zero to $L=\operatorname{arcosh}(R_0/M-1)<\infty$. Its differential agrees with $dx$. Here $\rho_g=(M\sinh y)^{-1/2}$ and the lower axial term is $-4M/r$. The canonical potential is
\[
 V_{\rm BH}(y)=\tfrac14+\frac{3}{4\sinh^2 y}-2\sech^2(y/2).
\]
The leading $3/(4y^2)$ at the inner endpoint gives the limit-point regular behavior $y^{3/2}$, corresponding to $h$ proportional to $r-2M$ to leading order. The other local behavior is not square integrable. With Dirichlet condition at $L$ the self-adjoint realization has compact resolvent: the semibounded closed form controls the ordinary $H^1$ norm after a constant shift, and its domain embeds compactly in $L^2(0,L)$. Its outer Weyl derivative is meromorphic and is real off its discrete real poles. Equivalently the ratio of the derivative to the value at $L$ is obtained from the regular real solution normalized at the inner endpoint.

\begin{proof}[Completion of the proof of Theorem~\ref{th:charged}]
For $\Imm\lambda>0$, write the decaying left and right fields as $F_-c_-$ and $F_+c_+$, respectively. Unit metric trace, equal electromagnetic traces and equal electromagnetic derivatives give three linear equations for the two entries of $c_-$ and the scalar $c_+$. Their coefficients are analytic Jost data. The determinant is nonzero in the coercive region by uniqueness, hence its zeros are isolated. Cramer's rule thus continues $\D$ meromorphically without requiring that the left value matrix be invertible at every energy. This is the same decaying selection as in Lemma~\ref{lem:interp}: the normalized germs coincide on an open subset of $\Imm\lambda>0$ adjacent to large negative real energies. Equality there would imply equality as meromorphic functions throughout the upper half-plane by analytic continuation, bypassing isolated poles. The large-real-$\tau$ Volterra bounds give continuous boundary values and invertible matching denominators there. Choose arbitrarily large real $\tau$ away from the discrete Schwarzschild poles. Formula \eqref{jump} has nonzero imaginary part, whereas the Schwarzschild response is real. This contradicts the analytic equality that would follow from a divergent reciprocal zero sum. The joint-zero assertion is simply inclusion of zero sets.
\end{proof}

It matters which source and termination enter this proof. For an auxiliary pair of identical half-lines of threshold $1/4$ with signed Weyl matrix $\diag(m,-m)$, $m=-\sqrt{1/4-\lambda}$, a rotation through $\pi/4$ makes the diagonal entries zero and the two off-diagonal entries $m$. Terminating one rotated coordinate by the real constant $K=-1$ gives the scalar Schur complement $m^2/K=\lambda-1/4$. Its branch discontinuity has disappeared. This is not a stellar model. It shows precisely why an indefinite stationary action and a regular center, without the physical source and exterior calculation, cannot suffice for the theorem.

\section{Reconstruction of a neutral isotropic equilibrium}\label{sec:inverse}
Now let the matter be a neutral isotropic perfect fluid, with bounded central pressure and density. We assume a regular center and ordinary interfaces as above, piecewise differentiable equilibrium fields, and the usual non-distributional matching for the scalar Liouville equation. The lapse is normalized at infinity. Choose any common $R_0$ beyond both material supports. Write $s=0$ for a strictly static fluid and $s=1$ for the irrotational limit. We compare the same branch in the two stars, not a union of unspecified branches.

Figure~\ref{fig:inverse} separates the uniqueness argument from the subsequent radial inversion.
\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/inversion.pdf}
\caption{Two steps in neutral, isotropic reconstruction (schematic). Here $\mathcal R_\ell$ denotes the measured gravitational amplitude ratio and $m_s$ the scalar Weyl function, not the enclosed mass. Equal data determine equal potentials for one common branch. Starting with the potential and Schwarzschild outer data, the radial equations recover a single equilibrium. Only the second step is tested numerically below.}
\label{fig:inverse}
\end{figure}

\subsection{What the sequence determines}
The established odd-parity fluid equation \cite[Sec.~V]{lp}, \cite{pani} can be written
\begin{equation}
 r^2h''-\frac{4\pi r^2(\epsilon+P)}{b^2}\,r h'
 -\frac{z-4m/r-(2s-1)8\pi r^2(\epsilon+P)}{b^2}\,h=0 .
 \label{neutral}
\end{equation}
Here $P$ is the equilibrium pressure, not a perturbation, and the energy density is $\epsilon$. Using $m'=4\pi r^2\epsilon$ and $N'/N=(m+4\pi r^3P)/(r^2b^2)$ gives $b'/b-N'/N=-4\pi r(\epsilon+P)/b^2$. The integrating factor and weight are $p=b/N$, $w=1/(Nbr^2)$. It follows that $dx/dr=\sqrt{w/p}=1/(rb)$ as before, and $(pw)^{1/4}=(Nr)^{-1/2}$. Put $S=\tfrac12(\log Nr)_x$. Multiplying $h$ by $(pw)^{1/4}$ gives a scalar canonical equation of the form \eqref{normal}, with
\begin{equation}
 V_s=S^2-S_x-\frac{4m}{r}-(2s-1)8\pi r^2(\epsilon+P).
 \label{potential}
\end{equation}
The regular center again selects the square-integrable half-line solution at the sampled large negative energies. The potential is real, bounded, and approaches $1/4$ with integrable tail under our hypotheses.

At each $\ell$ write $h=A f_\ell+B g_\ell$ in the fixed exterior basis, with $f_\ell$ applied and $g_\ell$ decaying. The measured ratio is $B/A$. The boundary line is spanned by $(f_\ell,f'_\ell)+(B/A)(g_\ell,g'_\ell)$ at $R_0$; the nonzero Wronskian ensures this vector cannot vanish. This interpretation also handles a vertical line without assigning it a finite logarithmic derivative. For sufficiently large degrees the proof of Lemma~\ref{lem:interp} separately excludes $h(R_0)=0$ and $A=0$. The affine change \eqref{affine} is determined by the known exterior and is common to both stars. Hence equality of the measured data gives equality of the scalar Weyl germs by Lemma~\ref{lem:interp}. The half-line Borg--Marchenko uniqueness theorem \cite{simon} now gives equality of $V_s(x)$ almost everywhere with \emph{fixed} endpoint $x=0$. Indeed reversing $x$ gives a regular left endpoint at $0$ and a limit-point end at infinity, and the usual normalized scalar Weyl derivative differs from ours only by the common minus sign of this reversal. This invokes uniqueness from a boundary Weyl function, not from a list of unweighted temporal eigenfrequencies.

\subsection{Recovering the geometry and the matter}
Two geometry variables suffice. Write $E=4\pi r^2\epsilon$ and $\Pi=4\pi r^2P$. The background equations and $r_x=rb$ give
\begin{align}
 b_x&=(1-b^2)/2-E,&
 \Pi&=2bS-(1+b^2)/2,&
 (\log N)_x&=2S-b .\label{bg}
\end{align}
The first follows by differentiating $b^2=1-2m/r$ and using $m'$. For the second, $(\log N)_x=((1-b^2)/2+\Pi)/b$ and $(\log r)_x=b$. Together they give the stated value of $\Pi$. The hydrostatic equation $P'_r=-(\epsilon+P)N'/N$ then reads
\[
 \Pi_x=2b\Pi-(E+\Pi)(2S-b).
\]
Differentiate the middle expression in \eqref{bg} instead to get $\Pi_x=2b_x S+2bS_x-bb_x$. Equating these formulas and substituting $E=(1-b^2)/2-b_x$ cancels the terms $(2S-b)b_x$ on the two sides. Division by $2b>0$ leaves
\begin{equation}
 S_x=-2S^2+4Sb-b^2-\tfrac12 . \label{sflow}
\end{equation}
In \eqref{potential} we may use $4m/r=2(1-b^2)$ and $8\pi r^2(\epsilon+P)=2(E+\Pi)$. Substituting \eqref{bg} and \eqref{sflow} gives, branch by branch,
\begin{align}
 V_0&=3S^2+b^2-2b_x-\tfrac32,\label{v0}\\
 V_1&=3S^2-8Sb+5b^2+2b_x-\tfrac32.\label{v1}
\end{align}
The promised inversion consists of \eqref{sflow} together with
\begin{equation}
 b_x=
 \begin{cases}
 \frac32S^2+\frac12b^2-\frac34-\frac12 V_0(x),&s=0,\\[2pt]
 \frac12V_1(x)-\frac32S^2+4Sb-\frac52b^2+\frac34,&s=1.
 \end{cases}
 \label{bflow}
\end{equation}
Schwarzschild fixes the initial data at $x=0$:
\begin{equation}
 r_0=R_0,\qquad b_0=N_0=\sqrt{1-2M/R_0},\qquad
 S_0=\frac{1-M/R_0}{2b_0}.
 \label{bdata}
\end{equation}
Once $b,S$ are known, integrate $(\log r)_x=b$ and $(\log N)_x=2S-b$ with these outer values. The mass and the two matter functions follow as
\begin{equation}
 m=\frac r2(1-b^2),\qquad
 \epsilon=\frac{(1-b^2)/2-b_x}{4\pi r^2},\qquad
 P=\frac{2bS-(1+b^2)/2}{4\pi r^2}.
 \label{matter}
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{th:inverse}]
Fix any finite interval $[-T,0]$. Both stars' $b,S$ remain in a bounded set there. The polynomial right sides in \eqref{sflow} and \eqref{bflow} are uniformly Lipschitz on that set in the unknowns, and the only measurable input $V_s$ agrees almost everywhere. The integral equations with data \eqref{bdata} therefore have identical solutions by Gronwall's inequality. The quadratures and \eqref{matter} give identical profiles on the interval. Since $T$ is arbitrary and $r_x=rb>0$, the equality covers all positive areal radii and extends to the regular center wherever point values are defined by continuity. This argument compares existing regular equilibria, not arbitrary proposed response sequences.
\end{proof}

The material radius, if not given, is the outer boundary of material support in the recovered profile. It is not an unknown normalization that can be silently divided out. In particular the input must refer to a fixed exterior basis, for instance one using $M$, not dimensionless numbers scaled by unknown powers of each star's radius. The result identifies the values $(\epsilon(r),P(r))$ sampled by one equilibrium; many microscopic constitutive laws can agree on those values.

\section{Algebraic and numerical controls}
\paragraph{Coupled-equation signs.}
When $Q=0$, substituting the two neutral background Einstein equations into $-r^2b^2 C_0$ gives $-4m/r-8\pi r^2(\epsilon+P)$, the $s=1$ coefficient in \eqref{neutral}. Independently, in a constant-charge electrovacuum $N=b=(1-2M/r+Q^2/r^2)^{1/2}$ the slow-rotation dipole
\[
 h=\alpha(2M/r-Q^2/r^2),\qquad a=-\alpha Q/r,\qquad z=2
\]
has zero residual in both \eqref{geq} and \eqref{eeq}. This dipole checks their relative sign and factor of four, not the theorem at $\ell\ge2$ or global charge compensation. Exact symbolic substitution also checks the Maxwell/Gauss cancellation, the signed off-diagonal identity, the two-species entrainment momentum contraction, \eqref{sflow}, \eqref{v0} and \eqref{v1}.

\paragraph{A continued hidden channel.}
As an auxiliary calculation, put the constant matrix
\[
 V=\begin{pmatrix}1/4+0.7&\beta\\-\beta&1/4-0.3\end{pmatrix}
\]
on $[-0.8,0]$ and the free threshold $1/4$ on the infinite ends of the network. For $\kappa=\sqrt{1/4-\lambda}$ chosen with positive real part, propagate left regular initial columns $(\Id,\kappa\Id)^T$ across the layer by the exponential of $0.8\left(\begin{smallmatrix}0&\Id\\V-\lambda\Id&0\end{smallmatrix}\right)$. Divide the derivative block by the value block on the right, in matrix order, to obtain $L_-$. The hidden exterior has $L_+=-\kappa$. Figure~\ref{fig:signed} compares six energies at each of $\beta=0,1,3$, with $\lambda=1/4+\tau^2+10^{-9}i$. For example, at $\beta=3$ the ratio $-\Imm\D/\tau$ is $1.11720$ at $\tau=2$, $0.99453$ at $\tau=4$, and $0.99988$ at $\tau=64$. The fixture also tests 45 right-half-plane values with $\lambda=-k^2$ whose minimum $\Ree(\D/k)$ is $0.9976795$. The rotated-source countercontrol gives exactly $\lambda-1/4$ instead. The layer is an example of an indefinite angular system, not an Einstein--Maxwell equilibrium or a stellar stability calculation.

\begin{figure}[!ht]
\centering\includegraphics[width=.98\linewidth]{figures/signed-control.pdf}
\caption{Constant-layer control, not a stellar model. Left: absolute deviation of the metric ratio from the leading value $1$ in \eqref{jump}; its sign is not displayed. Right: magnitude of the matched electromagnetic value under unit metric normalization. For $\beta=0$ this value is exactly zero and is omitted on the logarithmic axis. Markers are computed values; lines connect samples, not fits.}
\label{fig:signed}
\end{figure}

\paragraph{Inverting a known potential.}
Take the uniform-density interior with $R=1$, $M/R=0.2$, $b=\sqrt{1-2Mr^2}$ and $N=(3b(1)-b)/2$. It is an acausal but explicit fixture. In each branch form $V_s$ from its exact $b,S,b_x$ and integrate \eqref{sflow}--\eqref{bflow} plus the two quadratures from $r=1$ down to $0.05$. The potential is generated from the rearranged branch identities \eqref{v0}--\eqref{v1}; evaluating \eqref{potential} independently from the analytic lapse, density and pressure checks this shared algebra. A DOP853 integration (relative tolerance $2\cdot10^{-12}$, absolute tolerance $2\cdot10^{-13}$) gives the errors in Table~\ref{tab:errors}.
\par\medskip\noindent\begin{minipage}{\linewidth}
\centering
\captionof{table}{Largest reconstruction errors over 600 evaluation points on $0.05\le r\le 1$. The density error is relative; all other errors are absolute, with the stellar radius set to one. Both branches start from the analytic potential at the interior side of the surface; the mesh is uniform in $x$, not in $r$.}
\label{tab:errors}
\begin{tabular}{lcc}
\toprule
Quantity & Strictly static & Irrotational \\
\midrule
Absolute error in $b$ & $9.33\cdot10^{-12}$ & $6.16\cdot10^{-10}$\\
Absolute error in $S$ & $7.03\cdot10^{-12}$ & $8.83\cdot10^{-13}$\\
Absolute error in $r$ & $3.55\cdot10^{-12}$ & $1.03\cdot10^{-11}$\\
Absolute error in $N$ & $2.95\cdot10^{-12}$ & $1.37\cdot10^{-10}$\\
Relative error in $\epsilon$ & $4.55\cdot10^{-10}$ & $8.22\cdot10^{-7}$\\
Absolute error in $P$ & $2.03\cdot10^{-11}$ & $2.52\cdot10^{-11}$\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip
The division by $r^2$ in \eqref{matter} amplifies the density error. This test begins with the exact potential. It does not implement analytic continuation from integer samples or validate inversion from noisy data.

\section{Limits of the conclusions}
The discontinuity in \eqref{jump} is a feature of an auxiliary \emph{angular} spectral problem. It predicts neither temporal absorption nor a continuous temporal mode spectrum. The harmonic-sum bound does not preclude finitely many vanishing coefficients, specify which coefficients vanish, or bound the size of any observed response. Neither a finite set of samples nor the symbolic and numerical checks imply an astronomical horizon test.

The charged result is conditional on the stated equilibrium and retarded preparation. It constructs no mode-stable charge-compensated star and proves no stability theorem. For elastic variables, extra gauge sectors, singular interfaces or a derivative-dependent constitutive response one would have to derive the physical source, the principal differential operator and the exterior matching anew. For the perfectly isotropic neutral case, even complete exact data recover only the realized radial profile. Neither theorem is a classification of arbitrary material replacements for a horizon.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}